\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage[width=156mm,top=26mm,bottom=26mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,67,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={A fixed holonomic recurrence with undecidable positivity problem},
  pdfauthor={Piotr Bacik, Jo\"el Ouaknine, Emil Rugaard Wieser and James Worrell},
  pdfsubject={Linear recurrences with polynomial coefficients of degree at most one},
  pdfkeywords={holonomic sequences, positivity, undecidability, Hilbert's tenth problem, Skolem problem}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ii}{\mathrm i}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\coeff}[1]{[z^{#1}]}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\paperlink}[2]{\href{https://doi.org/#1}{#2}}

\title{A fixed holonomic recurrence\\[4pt]
   with undecidable positivity problem}
\author{Piotr Bacik$^{1,2}$\quad Jo\"el Ouaknine$^{1}$\quad
  Emil Rugaard Wieser$^{1}$\quad James Worrell$^{2}$}
\newcommand{\affiliations}{%
  \smallskip
  {\footnotesize
   $^1$\,Max Planck Institute for Software Systems, Saarland Informatics Campus, Saarbr\"ucken, Germany\\
   $^2$\,Department of Computer Science, University of Oxford, UK\par}}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\bfseries \@title\par}%
    \medskip{\large\@author\par}\affiliations
  \end{center}}
\makeatother

\begin{document}
\thispagestyle{plain}
\maketitle
\begin{abstract}
We construct a single holonomic (or P-finite) recurrence of order $10^{100}$ and degree~1
whose Positivity problem is undecidable. In other words, there is no algorithm that, given rational
initial values, determines whether every entry of the corresponding sequence is nonnegative.
The Ultimate Positivity problem is also undecidable for the same recurrence, as are the strict
variants of both Positivity and Ultimate Positivity. The proof is by reduction from Hilbert's
tenth problem. We also deduce undecidability of the Range Intersection and
Bivariate Skolem problems for holonomic sequences.
\end{abstract}

\section{The recurrence is fixed}

A sequence is \emph{holonomic} if it satisfies a nontrivial linear recurrence
with polynomial coefficients. In our main theorem the coefficients are affine.
Write $\N=\{0,1,\ldots\}$ and fix
\begin{equation}\label{eq:rec}
   \sum_{j=0}^r(a_j n+b_j)u_{n+j}=0\qquad(n\in\N),
   \qquad a_j,b_j\in\Q .
\end{equation}
Assume $a_r n+b_r\ne0$ on $\N$. The input is just
$(u_0,\ldots,u_{r-1})\in\Q^r$. \emph{Positivity} asks whether $u_n\ge0$
for every $n$. \emph{Ultimate Positivity} asks whether this holds for
all sufficiently large $n$. The strict variants use $u_n>0$.

\step{Related work}
For constant coefficients, Ouaknine and Worrell \cite{OW} decide Positivity
and Ultimate Positivity up to order five. At order two, Kenison et al.\
\cite[Theorem~1]{Kenison} decide Positivity for affine coefficients
with two distinct rational characteristic roots. Hagihara and Kawamura
\cite{Hagihara} classify the possible ultimate sign patterns at order two.
In arbitrary order, Ibrahim and Salvy \cite{Ibrahim} decide Positivity
for recurrences of Poincar\'e type with a unique simple dominant
eigenvalue and generic initial values.

\begin{theorem}\label{th:main}
There is a single recurrence \eqref{eq:rec} of order $r=10^{100}$ for which
all four problems are undecidable. Its leading coefficient is $n+r$
and its trailing coefficient is a nonzero constant. It suffices to vary just two rationals $x,y\ge0$ in the initial
vector $v_0+xv_1+yv_2$, with $v_0,v_1,v_2\in\Q^r$ fixed.
In both input models, Positivity and Strict Positivity are
co-c.e.-complete under computable many-one reductions.
\end{theorem}

A set is co-c.e.\ if its complement is computably enumerable (c.e.).
Completeness means that every co-c.e.\ set reduces to it by a computable
map preserving membership.

\step{The reduction}
Hilbert's tenth problem asks whether a polynomial with integer
coefficients has an integer zero. Fix an effective enumeration
$g_0,g_1,\ldots$ of such polynomials in any finite number of variables.
From $h$ we compute $x,y$ so that
\[
  \begin{aligned}
    g_h\text{ has no integer zero} &\ \Longrightarrow\ u_n>0
                    &&\text{for every }n,\\
    g_h\text{ has an integer zero} &\ \Longrightarrow\ u_n<0
                    &&\text{for infinitely many }n .
  \end{aligned}
\]
This reduces the complement of Hilbert's tenth problem to each of the four sign problems.

\newpage
\section{How to obtain a common affine recurrence}\label{sec:common}

The key is to put $x,y$ on the right of a first-order differential
equation. After clearing denominators the right side will have too low
a degree to enter the recurrence. The derivative on the left gives
the affine dependence on $n$. Define
\[
   I_j(w)=\int_0^w s^{j-1}e^{-s^4}\,ds\quad(j=1,2),\qquad
   G_{x,y}(w)=e^{w^4}\big(1+x I_1(w)+y I_2(w)\big).
\]
The integrands are entire. The Taylor coefficients at zero of $G_{x,y}$
are affine in $x,y$ with rational coefficients. Differentiating gives
\begin{equation}\label{eq:G}
     G_{x,y}'(w)=4w^3G_{x,y}(w)+x+yw .
\end{equation}
We will use the large degrees below to prescribe local behavior at
many roots of unity. The order follows from a degree calculation.

\begin{lemma}\label{lem:common}
Set $D=2\cdot10^{99}$. Let $U,V,R\in\Q[z]$ be fixed monic polynomials
with
\[
 \deg U=D,\qquad \deg V=v<D,\qquad \deg R=D-v.
\]
Assume $U(0)=0$, $V(0)=R(0)=1$, and $(1-z)^2$ divides $V$. Put
\[
   T=U/V,\qquad F_{x,y}(z)=R(z)G_{x,y}(T(z)),\qquad
   f_n(x,y)=\coeff{n}F_{x,y}(z).
\]
Then all sequences $(f_n(x,y))_{n\ge0}$ and the constant sequence $1$
satisfy the same recurrence of order $5D=10^{100}$ with affine
coefficients. The notation $\coeff{n}$ denotes the Taylor coefficient
at zero.
\end{lemma}

\begin{proof}
Write $J=U'V-UV'$, so $T'=J/V^2$. The chain rule and \eqref{eq:G} give
\begin{align}
  \alpha F_{x,y}'-\beta F_{x,y}
    &=R^2 V^2 J(xV+yU),                                  \label{eq:forced}\\
  \alpha&=V^5R,\qquad \beta=V^5R'+4U^3JR .               \notag
\end{align}
The leading term of $J$ is $(D-v)z^{D+v-1}$. Thus
\[
  \deg\alpha=D+4v,\qquad \deg\beta=5D-1,\qquad
  \deg\big(R^2V^2J(xV+yU)\big)\le4D+v-1<5D-1 .
\]
In $\beta$, the term $V^5R'$ has degree $D+4v-1<5D-1$.
Set $r=5D$ and write $\alpha_i=\coeff{i}\alpha$, $\beta_i=\coeff{i}\beta$,
with coefficients outside the degree range taken to be zero.
Take the coefficient of $z^{n+r-1}$ in \eqref{eq:forced} for $n\ge0$.
The right side contributes zero since it has degree at most $r-2$.
On the left, $\coeff{j}F_{x,y}'=(j+1)f_{j+1}$ gives
\begin{equation}\label{eq:common}
     \sum_{j=0}^r\big((n+j)\alpha_{r-j}-\beta_{r-1-j}\big)\, f_{n+j}=0 .
\end{equation}
The coefficients of $f_n$ and $f_{n+r}$ are $-4(D-v)$ and $n+r$,
respectively, since $\alpha_r=\beta_{-1}=0$, $\alpha_0=1$ and
$\beta_{r-1}=4(D-v)$. Thus \eqref{eq:common} has order exactly
$5D=10^{100}$. We make no claim of minimality. Its coefficients
$a_j=\alpha_{r-j}$ and $b_j=j\alpha_{r-j}-\beta_{r-1-j}$ are fixed.

Finally $\alpha$ is divisible by $(1-z)^2$ and $\beta$ by $1-z$,
since $J(1)=0$. Applying the left side of \eqref{eq:forced} to
$1/(1-z)$ gives the polynomial $\alpha/(1-z)^2-\beta/(1-z)$ of
degree at most $r-2$. Thus \eqref{eq:common} also holds for $f_n=1$.
\end{proof}

We will use the constant solution to make a finite prefix positive.
To control the remaining terms, we encode integer solutions by counting
turns of angles. This gives a real function whose sign detects solvability.
We choose $U,V,R$ so that Taylor coefficients sample that function.
Four rotations separate the contributions of $1,x,y$.
The counts in Sections~\ref{sec:test}--\ref{sec:interp} verify that
the degrees in Lemma~\ref{lem:common} suffice.

\newpage
\section{Encoding Diophantine equations by angles}\label{sec:angles}

Let $\mathcal S=\{h:g_h\text{ has an integer zero}\}$. This set is
c.e.\ by search. Jones's universal quadratic system \cite{Jones}
represents any c.e.\ set, as stated after Theorem~3.2 of \cite{Koppe}.
Fixing three of its $4+58$ variables for $\mathcal S$ leaves the
input $h$ and $58$ nonnegative integer unknowns. If the variables
start at $1$, represent $\{h+1:h\in\mathcal S\}$ and write the input
as $h+1$ and each unknown as $w+1$.

Keep each unknown $w$ and add an equation $w=e_1^2+\cdots+e_4^2$
with four fresh integer variables. By Lagrange's four-square theorem
this enforces $w\ge0$ while keeping the total degree at most two,
including in $h$. Thus a fixed finite family of integer polynomials
$P_\ell$ satisfies
\begin{equation}\label{eq:dprm}
   h\in\mathcal S\quad\Longleftrightarrow\quad
   \exists z\in\Z^{290}\ \ \forall\ell\quad P_\ell(h,z)=0 .
\end{equation}
Here $290=58+4\cdot58$. We will recover the $d=291$ entries of
$(h,z)$ and one extra integer from a single real time $t$.

For an angle $v$, let $m(v)$ be a nearest integer to $v/c$, where
$c=2\pi$. Thus $m(v)$ counts full turns, rounded to the nearest turn.
Set
\[
  s=d+2=293,\qquad q=2s+1=587,\qquad
  \phi_i(t)=t^{4q-i}+t^{5q-i}\quad(0\le i\le s).
\]
Our list $\mathcal V(t)=(t,t^2,\phi_0(t),\ldots,\phi_s(t))$ consists of
polynomials of degree at most $E=5q=2935$.
For $\mathbf N=(N_0,\ldots,N_s)$ define $d+1$ homogeneous cubics
\begin{equation}\label{eq:cubic}
  D_j(A,B,\mathbf N)= A^2N_j-2ABN_{j+1}+B^2N_{j+2}
  \qquad(0\le j\le d).
\end{equation}
We can prescribe the values of these cubics while every angle lies
close to an integer number of turns.

\begin{lemma}\label{lem:turns}
Let $\mathbf m$ be the vector of turn counts of $\mathcal V(t)$ in order.
For every $k=(k_0,\ldots,k_d)\in\Z^{d+1}$ there are arbitrarily large $t$ with
\[
    D_j(\mathbf m)=k_j\quad(0\le j\le d),\qquad
    \max_{v\in\mathcal V(t)} |v-cm(v)|=O_k(t^{-1/3}).
\]
\end{lemma}

\begin{proof}
Harman's theorem \cite[p.~299, (1) and (3)]{Harman} gives arbitrarily
large coprime positive integers $A,B$ with
\[
    |cA^2-B|<A^{-1/3}.
\]
Indeed, use the irrational number $c$, power $2$, coprimality parameter
$1$ and $\varepsilon=1/15$, so $2/5-\varepsilon=1/3$. Put $X=B/A$.
Then $A\asymp X$, $B\asymp X^2$ and
\begin{equation}\label{eq:low}
    X-cA=O(X^{-4/3}),\qquad X^2-cB=X(X-cA)=O(X^{-1/3}).
\end{equation}
We will perturb $X$ so little that these two turn counts stay fixed.
The remaining turn counts must solve a linear system over the integers.
We first solve it without regard to size, then use its kernel to
place the solution close to the desired angles.

\step{An integer solution and a small real solution}
With $A,B$ fixed, let $\mathcal A$ be the matrix of the map $\mathbf N\mapsto
(D_j(A,B,\mathbf N))_{j=0}^d$. Its first and last $d+1$ columns give triangular
matrices with determinants $A^{2(d+1)}$ and $B^{2(d+1)}$. By the
adjugate identity the image of $\mathcal A$ on integer vectors contains both
determinants times $k$. B\'ezout's identity therefore gives an integer
vector $\mathbf N$ with $\mathcal A \mathbf N=k$.
There is also a real vector $\eta$ with $\mathcal A\eta=k$ and all entries
$O_k(X^{-4})$. Take $\eta_0=\eta_1=0$ and use
\[
   \eta_{j+2}=\frac{k_j}{B^2}+\frac{2\eta_{j+1}}{X}
                     -\frac{\eta_j}{X^2}.
\]

\step{Two directions to adjust}
Multiplying $(\mathcal A w)_j$ by $X^j/A^2$ gives the second difference of the
numbers $X^iw_i$. Thus $\mathcal A w=0$ precisely when these numbers are affine
in $i$. In particular $\phi(X)=(\phi_i(X))_{i=0}^s$ lies in the kernel,
since $X^i\phi_i(X)=X^{4q}+X^{5q}$. A basis of the kernel is
\[
     v(4q),\ v(5q),\qquad v(a)_i=(a-i)X^{-i}.
\]
Consequently, for some real $\theta_4,\theta_5$,
\begin{equation}\label{eq:decomp}
   \mathbf N=\eta+\phi(X)/c+\theta_4 v(4q)+\theta_5 v(5q).
\end{equation}
We can change $\theta_4$ and $\theta_5$ independently by multiples of $B^s$,
changing $\mathbf N$ along with them. Indeed, $B^s X^{-i}=A^iB^{s-i}$ is an
integer, so both changes preserve integrality and the equation $\mathcal A \mathbf N=k$.

\step{One perturbation}
Set $t=X(1+c \tau X^{-3q})$. For bounded $\tau$ the binomial theorem gives
\begin{equation}\label{eq:two}
  \frac{\phi(t)-\phi(X)}{c}
   = X^q \tau\,v(4q)+X^{2q}\tau\,v(5q)+O(X^{-q}).
\end{equation}
The quadratic and higher terms are $O(X^{5q-6q})=O(X^{-q})$.
As $\tau$ varies, the second coefficient in \eqref{eq:two} changes $X^q$
times as fast as the first. We can therefore adjust the two in turn.

First arrange $|\theta_4|\le B^s/2$ and put $\tau_0=\theta_4/X^q$.
Next choose the representative of $\theta_5$ nearest to $X^{2q}\tau_0$
and put $\tau=\theta_5/X^{2q}$. Since $B^s=O(X^{q-1})$, we have
\[
  \tau_0=O(X^{-1}),\qquad
  |\tau-\tau_0|\le \frac{B^s}{2X^{2q}}=O(X^{-q-1}).
\]
Thus $X^{2q}\tau=\theta_5$ exactly, while $X^q\tau=\theta_4+O(X^{-1})$.
Comparing \eqref{eq:decomp} and \eqref{eq:two} yields
$\phi(t)/c=\mathbf N-\eta+O(X^{-1})=\mathbf N+O_k(X^{-1})$.
Also $t-X=O(X^{1-3q})$ and $t^2-X^2=O(X^{2-3q})$. By
\eqref{eq:low}, the turn counts of $t,t^2$ remain $A,B$. The other
turn counts are the entries of $\mathbf N$, so $\mathcal A \mathbf N=k$ gives the claim.
\end{proof}

\section{A sign test depending on two parameters}\label{sec:test}

Richardson \cite{Richardson} and Laczkovich \cite{Laczkovich} used
trigonometric functions to encode Diophantine equations. We need
polynomial arguments for every sine and cosine, and the input must
enter only through two scalar weights.

\step{Why two weights}
To test whether a real number $Y$ is close to an input value $\mu$,
we would like to use $(Y-\mu)^2$. Expanded, this requires both $\mu$
and $\mu^2$. We choose $\mu$ close to $c^3h$ and approximate
$\mu^2$ from above by a second weight $\nu$. For this we use
\[
  \gamma_j=\int_0^\infty s^{j-1}e^{-s^4}\,ds\quad (j=1,2),\qquad
  \mu=x\gamma_1,\qquad \nu=y\gamma_2 .
\]
The factors $\gamma_j$ arise from the integrals in Section~\ref{sec:common}.
They are positive and computable. For $A\ge1$ the
tail is bounded by $\int_A^\infty s^3 e^{-s^4}\,ds=e^{-A^4}/4$,
and on a finite interval one can integrate the exponential series.
Given $h$, choose rational $x,y\ge0$ such that
\begin{equation}\label{eq:choice}
       |\mu-c^3 h|<1/4,\qquad 0<\nu-\mu^2<1/4 .
\end{equation}
First choose $x$ so that $c^3h<x\gamma_1<c^3h+1/4$. With $\mu$
now fixed, choose $y$ so that $\mu^2<y\gamma_2<\mu^2+1/4$.
Each step asks for a rational in a nonempty open interval with
computable endpoints. Compute disjoint rational intervals enclosing
the two endpoints, then take any rational in the gap.

We next recover the integers in Lemma~\ref{lem:turns} using
polynomials, sines and cosines. Near a multiple of $2\pi$, the
imaginary part of $\log(e^{\ii v})$ is the small difference
$v-cm(v)$. We approximate this logarithm by a polynomial.

\newpage
\step{Approximating the turn counts}
Set $M=10^5$ and define
\[
  \delta(v)=|e^{\ii v}-1|,\qquad
  W(v)=v-\im\sum_{j=1}^{M}\frac{(-1)^{j+1}}{j}(e^{\ii v}-1)^j .
\]
For $\delta(v)\le1/2$ the principal logarithm of $e^{\ii v}$ equals
$\ii(v-cm(v))$. Bounding the tail of its series at $1$ gives
\begin{equation}\label{eq:log}
      |W(v)-cm(v)|\le 2\delta(v)^{M+1}.
\end{equation}
Apply $W$ entrywise to $\mathcal V(t)$, and set
$Y_j(t)=D_j(W(\mathcal V(t)))$. Replacing $W(v)$ by $cm(v)$
would give $c^3D_j(\mathbf m)$, by homogeneity.

\step{Testing the equations}
Write $P_\ell^*(Y)=Y_0^2 P_\ell(Y_1/Y_0,\ldots,Y_d/Y_0)$,
expanded as a homogeneous quadratic, also defined at $Y_0=0$.
We use $Y_0$ for the scale $c^3$ and $Y_1$ for the input $c^3h$.
Since $3.14159<\pi<3.14160$ gives $247.9<c^3<248.2$, we test
$Y_0$ against $248$.
Put
\begin{align}
  \mathcal E(t)&=(Y_0-248)^2+\sum_\ell P_\ell^*(Y)^2
            +t\sum_{v\in\mathcal V(t)}\delta(v)^4,                 \notag\\
  H(t)&=1+\nu+t\big(\mathcal E(t)+(Y_1-\mu)^2+\nu-\mu^2-1\big).
                                                               \label{eq:test}
\end{align}
The combination $(Y_1-\mu)^2+\nu-\mu^2=Y_1^2-2\mu Y_1+\nu$ makes
$H$ affine in $\mu,\nu$. The offset $1+\nu$ will absorb the error
in the Taylor coefficient estimate.

\begin{lemma}\label{lem:sign}
For the choices \eqref{eq:choice}, there is a threshold independent of
$h,x,y$ beyond which $H(t)>1+\nu$ if $h\notin\mathcal S$. If
$h\in\mathcal S$, then $H(t)\to-\infty$ along a sequence $t\to\infty$.
\end{lemma}

\begin{proof}
First assume only that $t\ge16$ and $\delta(v)\le t^{-1/4}$ for
every angle. Set $k_j=D_j(\mathbf m)\in\Z$. Both $W(v)$ and $cm(v)$
are $O(t^E)$ and their difference is at most $2t^{-(M+1)/4}$ by
\eqref{eq:log}. The expressions $Y_j$ and $P_\ell^*(Y)$ have degrees
three and at most six in the values of $W$. Replacing one factor at
a time leaves at most five other factors. Thus the total error is
$O(t^{5E-(M+1)/4})$, with $5E-(M+1)/4=-41301/4<-1$.
By homogeneity,
\begin{equation}\label{eq:round}
  Y_j=c^3k_j+O(t^{-1}),\qquad
  P_\ell^*(Y)=c^6P_\ell^*(k)+O(t^{-1}).
\end{equation}
These bounds involve only the fixed angles
and polynomials. Choose $t_*\ge16$ so that all errors are less
than $1$ for $t\ge t_*$ whenever the angle bounds hold.

Suppose now that $t\ge t_*$ and $H(t)\le1+\nu$.
Then $\mathcal E(t)+(Y_1-\mu)^2\le1$ by \eqref{eq:test}.
The penalty gives $\delta(v)\le t^{-1/4}$, so \eqref{eq:round}
applies. Using $|Y_0-248|\le1$, $|Y_1-\mu|\le1$ and \eqref{eq:choice},
we find
\[
  |c^3 k_0-248|\le2,\qquad |c^3(k_1-h)|\le 2+1/4 .
\]
Thus $k_0=1$ and $k_1=h$. Also $c^6|P_\ell^*(k)|\le2$, so each
integer $P_\ell^*(k)=P_\ell(h,k_2,\ldots,k_d)$ vanishes. This proves
$h\in\mathcal S$.

Conversely, take a witness $z$ in \eqref{eq:dprm}. Apply
Lemma~\ref{lem:turns} to $k=(1,h,z)$. Now
$\delta(v)\le |v-cm(v)|=O_k(t^{-1/3})$. This is at most $t^{-1/4}$
eventually, and $t\sum_v\delta(v)^4=O_k(t^{-1/3})\to0$.
Thus \eqref{eq:round} applies along these times, and
\[
  \frac{H(t)}t \longrightarrow
      (c^3-248)^2+(c^3h-\mu)^2+\nu-\mu^2-1<-5/8
\]
by \eqref{eq:choice} and $|c^3-248|<1/4$.
\end{proof}

\newpage
\step{Counting the phases}
Write $w_0=1$, $w_1=\mu$, $w_2=\nu$. Expand \eqref{eq:test} using
$\delta(v)^4=(2-e^{\ii v}-e^{-\ii v})^2$ and pair conjugate terms.
We obtain
\begin{equation}\label{eq:sum}
 H(t)=\sum_{j=1}^m w_{e_j}\re\!\left(A_j(t)e^{\ii Q_j(t)}\right),
 \quad e_j\in\{0,1,2\},\quad A_j\in\Q(\ii)[t],\quad Q_j\in\Z[t].
\end{equation}
All data $e_j,A_j,Q_j$ are fixed. A zero phase is allowed.
Indeed, each $W(v)$ is $v$ plus a sum of $e^{\ii l v}$ with
$|l|\le M$ and coefficients in $\Q(\ii)$. The largest products
come from $P_\ell^*(Y)^2$, a sum of products of four cubics.
They use at most twelve factors $W(v)$. Including the outer factor $t$
gives $\deg A_j\le12E+1=35221$ and $\deg Q_j\le E$. The separate
penalty term has amplitude degree at most two.

Each monomial of \eqref{eq:cubic} uses just one angle of the form
$\phi_i$. Thus at most four harmonics of such angles occur in a
product. Allowing zero, each has at most $1+2(s+1)M$ choices. For each of
$t,t^2$, the total harmonic order lies between $-12M$ and $12M$.
This also covers the penalty in \eqref{eq:test}. Collecting like phases
for each weight makes the bound independent of the number of equations.
Since $H(0)=1+\nu$, we have
\begin{equation}\label{eq:count}
 1\le m\le3(24M+1)^2\big(1+2(s+1)M\big)^4
             <2.07\cdot10^{44}<10^{45}.
\end{equation}

\section{Separating the three contributions}\label{sec:phases}

For $\xi^4=1$ and real $w>0$, substitution gives
$I_j(\xi w)=\xi^j I_j(w)$. Hence
\[
 e^{-w^4}G_{x,y}(\xi w)\longrightarrow
     \Lambda_\xi:=1+\mu\xi+\nu\xi^2 \qquad (w\to+\infty).
\]
Write $\Lambda=\Lambda_1=1+\mu+\nu$. We have
$|\Lambda_\xi|\le\Lambda$ for $x,y\ge0$. We will never divide by
$\Lambda_\xi$, which may vanish for general parameters. The point
of using four directions is the following identity.
\begin{equation}\label{eq:filter}
    \frac14\sum_{\xi^4=1}\xi^{-e}\Lambda_\xi=w_e\qquad(e=0,1,2).
\end{equation}
Indeed, the average of $\xi^j$ vanishes for $j=\pm1,\pm2$.
We will use four groups of roots of unity for each summand, one for
each direction in this identity.

\step{The sampling formula}
Fix the integers
\[
      a=50000,\qquad b=a-1,\qquad L=8a=4M=400000 .
\]
For $n\ge1$ let $t_n>1$ be the unique solution of $n=L(t_n-1)t_n^L$.
We will assign a direction $\xi_\zeta$, a real polynomial phase
$\Phi_\zeta$ and a polynomial amplitude $C_\zeta$ to each point of
a finite set $\mathcal Z$ of roots of unity. For real $t$ put
\begin{equation}\label{eq:sigma}
  \Sigma_n(t)=\sum_{\zeta\in\mathcal Z}
     \zeta^{-n} C_\zeta(t)e^{\ii\Phi_\zeta(t)}\Lambda_{\xi_\zeta}.
\end{equation}
The factor $\zeta^{-n}$ will come from rotating the integration
variable in Cauchy's formula. Section~\ref{sec:estimate} will show
that a normalized Taylor coefficient equals $\Sigma_n(t_n)$ up to an
absolute error $O(\Lambda/t_n)$. On one arithmetic progression we
want $\Sigma_n(t)=H(t)$ exactly. Elsewhere we arrange a positive
lower bound of order $\Lambda t^b$, large enough to absorb the error.

\newpage
\step{Four groups for one summand}
Index the $4m$ pairs $(j,k)$, $1\le j\le m$, $0\le k<4$, by
$i=4(j-1)+k+1$. Assign the pair the order $p_i=4(2i-1)$.
For every primitive root $\zeta$ of order $p=p_i$ set
\begin{equation}\label{eq:data}
  \omega=\zeta^{p/4},\quad \xi_\zeta=\omega^k,\quad
  \ii\Phi_\zeta=\omega Q_j,\quad
  C_\zeta=\frac{\xi_\zeta^{-e_j}}{4\varphi(p)}
                 A_j\big|_{\ii\mapsto\omega},
\end{equation}
where $\varphi(p)$ counts the primitive roots. The substitution acts
on the coefficients of $A_j$. Half the roots have $\omega=\ii$ and
half have $\omega=-\ii$. Conjugate roots contribute conjugate terms
in \eqref{eq:sigma}, so their sum is real for every $n$.

When $p$ divides $n$, all $\zeta^{-n}$ in this group equal $1$.
The contribution of the pair $(j,k)$ is then
\[
    \frac14\re\!\left(
      \ii^{-ke_j}A_j(t)e^{\ii Q_j(t)}\Lambda_{\ii^k}\right).
\]
If all four orders divide $n$, summing over $k$ gives the $j$th
term of \eqref{eq:sum} by \eqref{eq:filter}.

\step{Making the other indices positive}
Add the point $1$ and all primitive roots of orders $2p_i$.
These orders are distinct from the $p_j$ since $p_j/4$ is odd.
At the added points put $\xi_\zeta=1$, $\Phi_\zeta=0$ and take
\[
   C_1(t)=t^b,\qquad
   C_\zeta(t)=-\frac{t^b}{4m\varphi(2p_i)}
                    \quad(\ord\zeta=2p_i).
\]
Write $\Pi=\operatorname{lcm}_{1\le i\le4m}(2p_i)$.
The total added contribution is $\Lambda t^b\lambda_n$, where
\[
  \lambda_n=\frac{1}{4m}\sum_{i=1}^{4m}
      \frac{1}{\varphi(2p_i)}\sum_{\ord\zeta=2p_i}
                      (1-\re\,\zeta^{-n}).
\]
This follows by conjugate pairing. All terms are nonnegative
and all vanish for $\Pi\mid n$. Otherwise some $d'=2p_i$ fails to
divide $n$. For every primitive root of that order,
\[
  1-\re\,\zeta^{-n}\ge 1-\cos(2\pi/d')
                =2\sin^2(\pi/d')\ge8/(d')^2 ,
\]
using $\sin x\ge2x/\pi$ on $[0,\pi/2]$. Averaging over that group
alone gives $\lambda_n\ge\lambda_*:=2/(m(2p_{4m})^2)>0$.
The original groups have $|\Lambda_\xi|\le\Lambda$ and $\deg A_j<b$.
Thus, uniformly for $x,y\ge0$ and $t\ge1$,
\begin{equation}\label{eq:progression}
  \Sigma_n(t)=
  \begin{cases}
    H(t) & \Pi\mid n,\\
    \lambda_n\Lambda t^b+O(\Lambda t^{b-1}) & \Pi\nmid n .
  \end{cases}
\end{equation}
The degree calculation uses only the number $N$ of selected roots.
Each pair of orders $p_i,2p_i$ contributes at most $3p_i$ roots, so
\begin{equation}\label{eq:roots}
   N=|\mathcal Z|\le 1+\sum_{i=1}^{4m}3p_i
    =1+12(4m)^2=1+192m^2<2\cdot10^{92}.
\end{equation}

It is $N$ that governs the interpolation in the next section. The
possibly much larger period $\Pi$ only determines which indices
sample the sign test.

\newpage
\section{Choosing the three fixed polynomials}\label{sec:interp}

Near a selected root $\zeta$ put $\chi=1-z/\zeta$ and $u=1/\chi$.
As $\chi\to0$, we want the exponential in $G$ to have the same
large factor at every root, with the phase from \eqref{eq:sigma}.
Prescribe
\begin{align}
  T(z)&=\xi_\zeta u^M\left(1+\frac{\ii\Phi_\zeta(u)}{4u^L}
                              +O(u^{-L-a})\right),\notag\\
  R(z)&=u^{-b}C_\zeta(u)+O(u^{-a}).                         \label{eq:local}
\end{align}
The second expression is regular at $\zeta$ since $\deg C_\zeta\le b$.
As $\xi_\zeta^4=1$ and $4M=L$, taking the fourth power gives
\begin{equation}\label{eq:fourth}
   T(z)^4=u^L+\ii\Phi_\zeta(u)+O(u^{-a}).
\end{equation}
Indeed, the quadratic correction is $O(u^{2b-L})=O(u^{-a})$ and
higher powers are smaller.

\step{Clearing the poles}
Let
\[
  g(z)=\prod_{\zeta\in\mathcal Z}(1-z/\zeta),\qquad V=g^M .
\]
We included complete sets of primitive roots. Hence $g$ is
a product of cyclotomic polynomials up to sign. Thus $V$ is monic
since $M$ is even, $V(0)=1$, and $(1-z)^2$ divides $V$. By
\eqref{eq:roots},
\[
          v=\deg V=MN<2\cdot10^{97}< D=2\cdot10^{99}.
\]
At $\zeta$, the polynomial $V/\chi^M$ is nonzero. The first
condition in \eqref{eq:local} is the Taylor congruence
\[
 U\equiv \xi_\zeta\,\frac{V}{\chi^M}
  \left(1+\tfrac14\chi^L\ii\Phi_\zeta(1/\chi)\right)
                                      \pmod{\chi^{L+a}} .
\]
This fixes $L+a$ coefficients since $\deg\Phi_\zeta<L$. Likewise
$R\equiv\chi^b C_\zeta(1/\chi)\pmod{\chi^a}$ fixes $a$ coefficients.

\step{Fixing the degrees}
Write $U=z^D+U_0$ and $R=z^{D-v}+R_0$. Include the conditions
$U(0)=0$ and $R(0)=1$. By \eqref{eq:roots}, the numbers of prescribed
coefficients, including the values at zero, satisfy
\[
 \begin{aligned}
   N(L+a)+1&=450000N+1<10^{98}<D,\\
          Na+1&=50000N+1<2\cdot10^{97}<D-v.
 \end{aligned}
\]
Subtract the prescribed leading monomials from the Taylor data.
The Chinese remainder theorem for powers of distinct linear factors
then gives unique corrections $U_0,R_0$ of degrees less than
$N(L+a)+1$ and $Na+1$, respectively. Both leading monomials survive.

Work in the cyclotomic field $\Q(e^{2\pi\ii/\Pi})$. For an original
root of order $p$, every automorphism $\sigma$ sends
$\omega=\zeta^{p/4}$ to $\sigma(\zeta)^{p/4}$. By \eqref{eq:data},
$\sigma$ therefore sends $(\xi_\zeta,\ii\Phi_\zeta,C_\zeta)$ to
the triple at $\sigma(\zeta)$. In particular,
$\sigma(\ii\Phi_\zeta)=\sigma(\omega)Q_j=\ii\Phi_{\sigma(\zeta)}$.
The added roots have rational data constant on each order.
Since $\sigma$ sends $\chi$ to $1-z/\sigma(\zeta)$, it permutes the
congruences. Uniqueness now gives $U_0,R_0\in\Q[z]$.

This fixes $U,V,R$ independently of $h,x,y$. To see explicitly
what varies, write
\[
  F_0=R e^{T^4},\qquad F_1=F_0 I_1(T),\qquad F_2=F_0 I_2(T).
\]
Then $F_{x,y}=F_0+xF_1+yF_2$. By Lemma~\ref{lem:common} the
Taylor coefficients of each $F_j$ satisfy \eqref{eq:common}.
For $j=1,2$ this follows by subtracting the solution for $x=y=0$
from the solutions for $(1,0)$ and $(0,1)$, respectively.

\newpage
\section{Sampling by Taylor coefficients}\label{sec:estimate}

\begin{proposition}\label{prop:sample}
Let $n\ge1$, let $t=t_n$ be given by $n=L(t-1)t^L$, and put
\[
  \rho=1-1/t,\qquad \kappa=n\big((L+1)t-L\big),\qquad
  c_n=\frac{\rho^{-n}\exp(t^L)}{t^b\sqrt{2\pi\kappa}} .
\]
Then $c_n>0$ and $c_n\to\infty$. There are constants $C,t_0>0$
independent of $x,y$ such that, for all $x,y\ge0$ and $t_n\ge t_0$,
\begin{equation}\label{eq:target}
    \left|\frac{f_n(x,y)}{c_n}-\Sigma_n(t_n)\right|
                      \le C\frac{\Lambda}{t_n}.
\end{equation}
\end{proposition}

\begin{proof}
Since $\kappa\asymp t^{L+2}$ and $\rho^{-n}\ge1$, the claims
about $c_n$ follow. We use $1+x+y=O(\Lambda)$ throughout, since
$\gamma_1,\gamma_2>0$ are fixed. Integrating along the segment from
$0$ to $w$ gives, for $G=G_{x,y}$,
\begin{equation}\label{eq:global}
 |G(w)|\le (1+x|w|+y|w|^2/2)\exp\big(\max\{0,\re(w^4)\}\big).
\end{equation}
Indeed, for $s=\tau w$, $0\le\tau\le1$, the exponential inside the
integral is $\exp((1-\tau^4)w^4)$. The prefactor in
\eqref{eq:global} is $O(\Lambda(1+|w|^2))$.

For some $\sigma_0>0$, uniformly for $\xi^4=1$ and $|w/(\xi t^M)-1|\le1/10$,
\begin{equation}\label{eq:sector}
  G(w)=e^{w^4}\big(\Lambda_\xi+O(\Lambda e^{-\sigma_0t^L})\big).
\end{equation}
To see this, write $I_j(w)=\xi^j I_j(w/\xi)$. Integrate first to
$|w|$ on the real axis, then along a short circular arc to $w/\xi$.
The angle is less than $\pi/12$, so $\re(s^4)\ge |w|^4/2$ on the
arc. Hence the arc integral is
$O(|w|^j e^{-|w|^4/2})$. The real tail is bounded as in
Section~\ref{sec:test}. This proves \eqref{eq:sector} since
$|w|^4\asymp t^L$.

\step{Cauchy's integral}
Since $V$ has no zeros in $|z|<1$, Cauchy's formula gives
\[
  f_n(x,y)=\frac{\rho^{-n}}{2\pi}\int_{-\pi}^{\pi}
         R(\rho e^{\ii\psi})G(T(\rho e^{\ii\psi}))e^{-\ii n\psi}\,d\psi .
\]
Near $\zeta$ write $z=\zeta\rho e^{\ii\theta}$ with angles taken modulo $2\pi$. Then
$e^{-\ii n\psi}=\zeta^{-n}e^{-\ii n\theta}$ and
$u=(1-\rho e^{\ii\theta})^{-1}$ equals $t$ at $\theta=0$.
Take the central arcs $|\theta|\le\varepsilon_t=t^{-1-3a}$.
Since $\mathcal Z$ is fixed and finite, they are disjoint for all
sufficiently large $t$.

\step{On a central arc}
Subtraction of the two reciprocals gives
\[
    |u|\le t,\qquad |u-t|\le t^2|\theta|\le t^{1-3a}.
\]
Angular differentiation acts as $\ii u(u-1)\,d/du$. In particular
\[
  \frac{d}{d\theta}u^L=\ii L(u-1)u^L,\qquad
  \frac{d^2}{d\theta^2}u^L=-L(u-1)u^L\big((L+1)u-L\big).
\]
At $\theta=0$ these are $\ii n$ and $-\kappa$. The third derivative
is $O(t^{L+3})$ on the arc. Therefore
\begin{equation}\label{eq:taylor}
    u^L-\ii n\theta=t^L-\tfrac12\kappa\theta^2+O(t^{-a}),
    \qquad t^{L+3}\varepsilon_t^3=t^{-a}.
\end{equation}
The cancellation of the linear term explains the choice of $t_n$.

\newpage
\step{Integrating the central arcs}
The phase variation satisfies $\Phi_\zeta(u)-\Phi_\zeta(t)=O(t^{b-1}|u-t|)=O(t^{-a})$.
Also $u^{-b}C_\zeta(u)$ is a polynomial in $1/u$, and
$|1/u-1/t|\le|\theta|$. Hence $R(z)=t^{-b}C_\zeta(t)+O(t^{-a})$
by \eqref{eq:local}. Since $T(z)/(\xi_\zeta t^M)\to1$ uniformly on
the arc, we can combine \eqref{eq:fourth}, \eqref{eq:sector} and
\eqref{eq:taylor} to get
\[
 e^{-\ii n\theta}R(z)G(T(z))
 =e^{t^L-\kappa\theta^2/2}
 \left(t^{-b}C_\zeta(t)e^{\ii\Phi_\zeta(t)}\Lambda_{\xi_\zeta}
                         +O(\Lambda t^{-a})\right).
\]
Here $t^{-b}C_\zeta(t)$ is bounded and $\Phi_\zeta(t)$ is real.
We used $e^{O(t^{-a})}=1+O(t^{-a})$ and $|\Lambda_{\xi_\zeta}|\le\Lambda$.

Since $\kappa\asymp t^{L+2}$, we have
$\varepsilon_t\sqrt\kappa\asymp t^a$. The integral of the Gaussian
on this arc is $\sqrt{2\pi/\kappa}$ up to an exponentially small
relative error. Including $\zeta^{-n}\rho^{-n}/(2\pi)$ and dividing
by $c_n$, the arc contributes
\[
  \zeta^{-n} C_\zeta(t)e^{\ii\Phi_\zeta(t)}\Lambda_{\xi_\zeta}
                                  +O(\Lambda/t).
\]
The error is absolute, since $t^b t^{-a}=t^{-1}$. This matters on
multiples of $\Pi$, where the terms of size $\Lambda t^b$ cancel.

\step{The rest of the circle}
Take disjoint fixed angular neighborhoods of the roots small enough
for \eqref{eq:fourth} to apply when $t$ is large. For $t\ge2$,
\[
   |u|^{-2}=t^{-2}+2\rho(1-\cos\theta)
   \quad\Longrightarrow\quad
   t^L-|u|^L\ge \sigma_1\min\{t^{L+2}\theta^2,t^L\}
\]
for a constant $\sigma_1>0$. Indeed, put $X=2\rho t^2(1-\cos\theta)$.
Then $X\ge 2t^2\theta^2/\pi^2$ for $|\theta|\le\pi$ and
$1-(1+X)^{-L/2}\ge X/(1+X)\ge\tfrac12\min\{X,1\}$.
When $|\theta|\ge\varepsilon_t$, the loss is at least
$\sigma_1t^{L+2}\varepsilon_t^2=\sigma_1t^{2a}$. The other terms in
\eqref{eq:fourth} are $O(t^b)$, and away from these neighborhoods
$T$ is bounded. Since $b<2a<L$, for some $\sigma_2>0$ and all
large $t$ we have $\max\{0,\re(T^4)\}\le t^L-\sigma_2t^{2a}$
off the central arcs. Since $R$ is bounded and $|T|=O(t^M)$,
\eqref{eq:global} bounds the remaining integral divided by $c_n$ by
\[
   O\!\left(\Lambda t^{2M+b}\sqrt\kappa\,e^{-\sigma_2t^{2a}}\right)
   =o(\Lambda/t).
\]
The finite sum of the arc errors is still $O(\Lambda/t)$, with the
constant independent of $x,y$. This proves \eqref{eq:target}.
\end{proof}

\step{Bounding the constants}
The proof supplies effective bounds for $C,t_0$ in \eqref{eq:target}.
Choose a rational radius less than a quarter of the minimum distance
between distinct roots in $\mathcal Z$. In \eqref{eq:local}, cancel
the prescribed powers of $1-z/\zeta$ in the remainders. On the disk
about $\zeta$, root separation bounds all remaining denominators
away from zero. Outside the disks use the product for $V$.
Bound polynomials on $|z|\le1$ by sums of absolute coefficients.
For the central arcs use the inequality
$|e^w-1|\le |w|e^{|w|}$ and the Gaussian tail estimate
$\int_x^\infty e^{-s^2/2}\,ds\le e^{-x^2/2}/x$ for $x>0$.
To turn any exponential tail into an inverse power, use
$e^{-w}\le j!/w^j$ for $w>0$ and a sufficiently large integer $j$.

\newpage
\section{Only the initial values vary}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Given $h$, choose $x,y$ by \eqref{eq:choice} and write $f_n=f_n(x,y)$.
We first control the signs for large $n$.

\step{If $g_h$ has no integer zero}
Lemma~\ref{lem:sign} gives $H(t)>1+\nu$ for $t\ge t_*$.
Since $\mu^2<\nu$, we have $\Lambda\le 2(1+\nu)$.
Combining \eqref{eq:progression} with \eqref{eq:target} gives, for
$t=t_n\ge\max\{1,t_*,t_0\}$ and a fixed $C'>0$,
\[
   \frac{f_n}{c_n\Lambda}\ge
     \begin{cases}
       1/2-C'/t                 & \Pi\mid n,\\
       t^b(\lambda_*-C'/t)      & \Pi\nmid n .
     \end{cases}
\]
Indeed, in the second line the error $C/t$ is at most $Ct^{b-1}$.
Choose one integer $T_*>\max\{1,t_*,t_0,2C',C'/\lambda_*\}$ and put
$n_0=L(T_*-1)T_*^L$. Then $t_n\ge T_*$ for $n\ge n_0$. Both
bounds are positive, so $f_n>0$ for all $n\ge n_0$ whenever
$h\notin\mathcal S$.

\step{If $g_h$ has an integer zero}
Take arbitrarily large $T_0$ along which $H(T_0)\to-\infty$.
Choose $n$ to be a nearest multiple of $\Pi$ to $L(T_0-1)T_0^L$.
The rounding error is at most $\Pi/2$, a fixed constant. As
$L(t-1)t^L\sim Lt^{L+1}$, we have $t_n\sim T_0$, and the derivative
is asymptotic to $L(L+1)t^L$. Thus $t_n-T_0=O(T_0^{-L})$.
Both $\deg A_j$ and $\deg Q_j$ are below $b$, so differentiating
\eqref{eq:sum} gives $H'(t)=O(\Lambda t^{2b})$. Since $2b<L$,
\eqref{eq:progression}, \eqref{eq:target} and the mean value theorem give
\[
  \frac{f_n}{c_n}=H(T_0)+O(\Lambda T_0^{2b-L})+O(\Lambda/t_n)
                   \longrightarrow-\infty .
\]
Here $h$ is fixed. In particular $f_n$ tends to $-\infty$
along these indices, since $c_n\to\infty$.

\step{The finite prefix}
Write $f_{j,n}=\coeff{n}F_j$ for the three fixed series of
Section~\ref{sec:interp}. Thus $f_n=f_{0,n}+x f_{1,n}+y f_{2,n}$.
Choose one positive integer $B_0$
larger than $|f_{j,n}|$ for $j=0,1,2$ and $0\le n<n_0$. Put
\begin{equation}\label{eq:final}
    u_n=f_n+B_0(1+x+y),\qquad
    v_j=(f_{j,n}+B_0)_{0\le n<r}\quad(j=0,1,2).
\end{equation}
By Lemma~\ref{lem:common} the constant sequence satisfies
\eqref{eq:common}, so $u$ satisfies the same recurrence and its
initial vector is $v_0+xv_1+yv_2$. The added constant makes every
term before $n_0$ positive. When $h\in\mathcal S$, it cannot remove
the unbounded negative subsequence. We have proved
\[
 \begin{aligned}
    h\notin\mathcal S &\ \Longrightarrow\ u_n>0
                    &&\text{for every }n,\\
    h\in\mathcal S &\ \Longrightarrow\ u_n<0
                    &&\text{for infinitely many }n .
 \end{aligned}
\]

The map from $h$ to the pair $(x,y)$ is computable by \eqref{eq:choice}.
The vectors in \eqref{eq:final} are fixed rational data, so the
full initial vector is computable too. Thus the complement of
$\mathcal S$ reduces to all four problems in either input model.
To see that $\mathcal S$ is c.e.-complete, take any c.e.\ set
$\mathcal S'$ and let $P'_\ell$ be its polynomials in \eqref{eq:dprm}.
Given $h$, search the enumeration for an index $i$ with
$g_i(z)=\sum_\ell P'_\ell(h,z)^2$. Then $h\in\mathcal S'$ if and only
if $i\in\mathcal S$. Since some c.e.\ sets are undecidable, all four
problems are undecidable. A search through the rational terms detects
failure of Positivity or Strict Positivity, so both are co-c.e.-complete.
\end{proof}

\step{Computing the fixed data}
A common $n_0$ suffices for the reduction. One may also bound it
from the fixed system \eqref{eq:dprm}. In \eqref{eq:round}, bound
each $W(v)$ and $cm(v)$ by $6t^E$ under the angle hypothesis and
sum absolute coefficients to obtain $t_*$. The coefficient sums
in \eqref{eq:sum} bound the error in \eqref{eq:progression}.
Together with the bounds of Section~\ref{sec:estimate}, this gives
$n_0$ by the displayed inequalities for $h\notin\mathcal S$.
The required finite Taylor expansions use rational arithmetic by
\eqref{eq:G} and $T(0)=0$. No bound on a witness in \eqref{eq:dprm}
is needed.

\newpage
\section{Range intersection and the bivariate Skolem problem}\label{sec:consequences}

\begin{corollary}\label{cor:skolem}
It is undecidable whether the ranges of two integer-valued holonomic
sequences intersect, even when the second sequence is $(-m-1)_{m\ge0}$.
It is also undecidable whether an integer-valued bivariate holonomic
sequence has a zero in $\N^2$.
\end{corollary}

\begin{proof}
Let $u$ satisfy the recurrence of Theorem~\ref{th:main}. Choose positive
common denominators $A$ for the $a_j,b_j$ and $B$ for the initial values.
Set $s_n=B A^n n!\,u_n$. Since the leading coefficient is $n+r$,
multiplying \eqref{eq:rec} by $B A^{n+r}(n+r-1)!$ gives
\[
  s_{n+r}=-\sum_{j=0}^{r-1} A^{r-j}(a_jn+b_j)
        \Bigl(\prod_{k=j+1}^{r-1}(n+k)\Bigr)s_{n+j}.
\]
The recurrence has integer polynomial coefficients and integer initial
values. Thus $s_n$ is an integer with the same sign as $u_n$, and
\[
  \exists n\quad u_n<0
  \quad\Longleftrightarrow\quad
  \exists n,m\in\N\quad s_n=-m-1
  \quad\Longleftrightarrow\quad
  \exists n,m\in\N\quad s_n+m+1=0 .
\]
The middle condition is range intersection. The last asks for a zero
of $s_n+m+1$. This array has zero second difference in $m$. In $n$,
applying the recurrence operator above leaves a polynomial of degree
at most $r$, which $r+1$ forward differences annihilate.
Thus the array is holonomic. Either test would decide Positivity.
\end{proof}

\section*{AI acknowledgement}
Results were generated by steering ChatGPT Astra~6.2 \&~6.3 to prove
undecidability for smaller and smaller classes of recurrences, building
on prior results. Arguments have been audited by separate sessions of
Astra~6.3. All exposition is AI-written. The authors will write an article
based on the AI-generated output presented here.

\end{document}